\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={An improved frequency bound for union-closed families},
  pdfauthor={Bogdan Dumitru},
  pdfsubject={Conditional resampling and the union-closed sets conjecture},
  pdfkeywords={union-closed families, Frankl's conjecture, entropy, conditional resampling},
  pdflang={en},bookmarksnumbered=true}
\usepackage{etoolbox}
\apptocmd{\thebibliography}{%
  \raggedright
  \setlength{\itemsep}{0.9\baselineskip}%
  \setlength{\parsep}{0pt}%
  \interlinepenalty=10000\relax
}{ }{\PackageError{paper}{Cannot set bibliography spacing}{}}

\newtheorem{thml}{Theorem}

\newtheorem{mytheorem}{Theorem}[section]
\newtheorem{mylemma}[mytheorem]{Lemma}
\newtheorem{myproposition}[mytheorem]{Proposition}

\theoremstyle{definition}
\newtheorem{myremark}[mytheorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\K}{\widehat K}
\newcommand{\HH}{H_{\rm cap}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\hh}{\overline h}
\newcommand{\one}{\mathbf 1}
\newcommand{\Sc}{\overline S}
\newcommand{\alres}{\alpha_{\rm res}}
\newcommand{\loss}{B_{\rm loss}}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\sz}{\cite{SZ}}

\title{An improved frequency bound for union-closed families}
\author{Bogdan Dumitru}
\newcommand{\authoraddress}[2]{%
  \par\noindent #1\\
  Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
  \textit{Email address:} \href{mailto:#2}{\nolinkurl{#2}}\par\medskip}
\newcommand{\authoraddresses}{%
  \par\bigskip{\small
  \authoraddress{Bogdan Dumitru}{bogdan.dumitru@fmi.unibuc.ro}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that in every finite union-closed family containing a nonempty
set, some element belongs to more than \(40.43\%\) of the members.
More precisely, we obtain the lower bound \(701604297/1735355000\),
improving on \(2807169/6944990\) due to Shao and Zhou.
In their argument one predicts the absence of an element twice,
first from the preceding elements alone and then with additional
information obtained by shifting. We use the mean error of the
second prediction to choose the comparison with two random
decompositions of the same union. We give a finite sufficient condition
for this comparison and use it to increase the coefficient of a
pairing inequality. The proof relies on the analytic estimates of
Shao and Zhou and is computer-assisted.
\end{abstract}

\section{Introduction}\label{sec:intro}

A family \(\F\) of sets is \emph{union-closed} if \(A\cup B\in\F\)
for every \(A,B\in\F\). For a finite union-closed family containing
a nonempty set, let
\[
 p_*(\F)=\max_{x\in\bigcup\F}
       \frac{|\{A\in\F\mid x\in A\}|}{|\F|}.
\]
Frankl's union-closed sets conjecture asserts that \(p_*(\F)\ge 1/2\).
Equality holds, for instance, for the power set of any nonempty finite
set. We refer to Bruhn and Schaudt~\cite{BS} for a survey of this problem.

Gilmer~\cite{Gilmer} proved the first positive absolute lower bound,
namely \(p_*(\F)\ge0.01\).
His argument starts from a simple observation. If \(X,Y\) are independent
uniform members of \(\F\), then
\[
 H(X\cup Y)\le \ln|\F|=H(X).
\]
On the other hand, if all the elements occur with sufficiently small
probability, one can prove the reverse strict inequality by exposing
the elements one at a time. This approach led to the bound
\((3-\sqrt5)/2\) in~\cite{AHS,CL,Pebody,Sawin}.

There is more information in the decompositions of a union than in
the union alone. To see how one can use it, let \(Z=X\cup Y\) and,
conditionally on \(Z\), choose two decompositions
\(Z=X^1\cup Y^1=X^2\cup Y^2\) independently according to the
conditional law of \((X,Y)\). Each of the four sets obtained by
taking the union of a member of the first pair and a member of the
second pair belongs to \(\F\). The dependence between the four sets
is useful here. At an element outside \(Z\) all four indicators vanish,
whereas at an element of \(Z\) at most one of them can vanish.
Yang and Zhang~\cite{YZ} obtained a two-fifths bound by recording
additional binary labels and considering all four unions.
Correia~\cite{Correia} and Long~\cite{Long} obtained the bounds
\(0.40111\) and \(0.40168\), respectively, by related resampling methods.
Shao and Zhou~\sz\ combine this resampling method with a shifting
argument on conditional families. They obtain
\[
 p_*(\F)\ge \frac{2807169}{6944990}=0.404200582002\ldots .
\]
We improve their bound as follows.

\begin{thml}\label{th:main}
For every finite union-closed family \(\F\) with \(\bigcup\F\ne\varnothing\),
\[
 p_*(\F)\ \ge\ \frac{701604297}{1735355000}\ >\ 0.4043 .
\]
\end{thml}

\medskip
\noindent\textbf{Our contributions.}
Consider the prediction of the absence of an element from a random
member of \(\F\), given the elements already exposed. Denote the
conditional probability of absence by \(Q\). The shifting argument
supplies an additional label. If \(y\) denotes the conditional probability
after this label is given and \(\mathcal L\) is the original information,
then \(Q=\E[y\mid\mathcal L]\). The two applications of the pairing
inequality in~\sz\ involve \(y\), whereas the resampling comparison
uses \(Q\). Passing from \(y\) to \(Q\) can lose information even
about the average accuracy of the prediction.

For example, suppose \(Q=0.6\). A label carrying no information gives
\(y=0.6\). A label revealing the bit gives \(y=1\) with probability
\(0.6\) and \(y=0\) otherwise. The best prediction given the label has
error \(0.4\) in the first case and zero in the second. Its mean
error in general is
\[
 b=\E\min\{y,1-y\}.
\]
Shao and Zhou already divide the possible values of \(b\) into
intervals in their analysis of the shifted family. To pass to the
resampling comparison, they use a function of \(Q\) that works for
all these intervals at a given entropy. We call such a function
a \emph{price}, since its expectation bounds the cost of the
additional information.

Although \(y\) depends on the random set, \(b\) is fixed as soon as
the element and the order of exposure have been chosen. We can
therefore keep the interval containing \(b\) throughout the
resampling comparison. For each such interval we choose the price
and the coefficients of the resampling inequality jointly.
Proposition~\ref{prop:price} and Lemma~\ref{lem:corner} give the two
finite tests which make this possible.

The second pairing inequality is an inequality between sums. We
increase its coefficient from \(0.42\) to \(0.462\) throughout the
set of coordinates to which it applies. A second multiplier can be
chosen locally at each coordinate. We also allow
a small deficit for some orders of exposure and compensate for it
when averaging over the orders. Finally, we decrease the fraction
of the experiment reserved for the estimates on coordinates of low
conditional entropy.

We give the entropy reduction in Section~\ref{sec:entropy} and the two
applications of pairing in Section~\ref{sec:pair}. Sections~\ref{sec:cost}
and~\ref{sec:price} deal with the change of order and the construction of
the prices. In Section~\ref{sec:core} we prove the estimate for the
coordinates of high conditional entropy. We treat the remaining
coordinates in Section~\ref{sec:tail}. Section~\ref{sec:checks} describes
the computer verification.

We use the analytic estimates of Shao and Zhou~\sz, version~1.
In particular, we use their estimates for conditional reports and
the two bounds for the entropy gained on the coordinates of low
conditional entropy. We state where these enter, with the parameters
needed here.

\section{The entropy comparison}\label{sec:entropy}

Throughout the paper logarithms are natural. We write \(H\) for
Shannon entropy and put
\[
 h(q)=-q\ln q-(1-q)\ln(1-q),\qquad u(q)=\min\{q,1-q\},
 \qquad J(a,b)=(a+b)h\left(\frac{a}{a+b}\right).
\]
Conditional probabilities are used only on events of positive probability.
The values at the boundary are defined by continuity. In particular,
\(J(0,0)=0\). We shall use repeatedly that \(J\) is concave and
nondecreasing in each argument, as follows from
\begin{equation}\label{eq:J}
 J(a,b)=\inf_{0<r<1}\{-a\ln r-b\ln(1-r)\}\qquad(a,b\ge0).
\end{equation}
All terminating decimals used as parameters denote exact rational numbers.

Let \(n=|\F|\) and write \(p_*=p_*(\F)\). We may assume that \(n>1\),
since otherwise \(p_*=1\). We may also assume that the ground set is
finite. Indeed, keep just one representative of every nonzero
incidence pattern on the \(n\) members. Intersecting with the set of
representatives preserves unions, distinguishes the original members
and leaves \(p_*\) unchanged. We identify a set with its indicator
vector and refer to a member of the family as a row.

\subsection{Thinning and the order of exposure}
Fix the parameters
\[
 p=0.4042,\qquad s=1-p,\qquad \eta=0.03,\qquad c=2s-2\eta-1=0.1316 .
\]
For \(0<t\le1\) such that \(tp_*\le p\), let \(E\) be a Bernoulli
random variable of mean \(t\). If \(E=1\), let \(X\) be uniform on
\(\F\), and if \(E=0\), let \(X=\varnothing\). Let \((E',Y)\) be an
independent copy of \((E,X)\). We refer to \(E,E'\) as the signals.
We have
\begin{equation}\label{eq:cap}
 H_0:=H(X\mid E)=t\ln n,\qquad
 H_Z:=H(X\cup Y\mid E,E')\le\HH:=(2t-t^2)\ln n .
\end{equation}
Indeed, the union is known if both signals are zero and belongs to
\(\F\) otherwise. This also explains why the empty set need not
belong to \(\F\).

We use the order of exposure of~\sz. As long as possible, delete a
coordinate whose entropy given \(E\) and all the other remaining
coordinates is less than \(0.12\). Denote the set of deleted coordinates
by \(I\). Next repeat this procedure with threshold \(0.58\), denoting
the new deletions by \(M\) and the remaining coordinates by \(R\).
Break ties deterministically. We call \(I\) the \emph{tail} and
\(V=R\cup M\) the \emph{core}.

Give the coordinates in \(R\) independent uniform clocks on \([0,1]\)
and read them in increasing order of their clocks. Then read \(M\)
and \(I\), each in reverse deletion order. The clocks and the auxiliary
random choices in Section~\ref{sec:cost} are independent of the signals
and rows. We fix these public choices when taking entropies, and
denote averaging over them by \(\E_{\ord}\).

For a fixed order write \(X_{<i}\) for the prefix preceding \(i\) and set
\[
 Q_i=\PP(X_i=0\mid E,X_{<i}),\qquad e_i=\E h(Q_i),\qquad
 T=\sum_{i\in I}e_i=H(X_I\mid E,X_V).
\]
The chain rule gives \(\sum_i e_i=H_0\). At a deleted coordinate the
prefix consists of exactly the other coordinates present at deletion.
By monotonicity of conditional entropy and \(\E Q_i\ge s>1/2\),
\begin{equation}\label{eq:regions}
 e_i\in
 \begin{cases}
  [0,0.12) &\text{if }i\in I,\\
  [0.12,0.58) &\text{if }i\in M,\\
  [0.58,h(s)] &\text{if }i\in R.
 \end{cases}
 \qquad h(s)<0.675 .
\end{equation}
In particular \(T\) does not depend on the order of \(R\).

\subsection{Two conditional samples}
We recall the construction of~\cite[Section 2]{SZ}. Let
\(P_0=(X,Y)\) and let
\[
 C_0=(E,E',X\cup Y),\qquad C_m=(C_0,N)
\]
be the two records on which we shall condition. The additional record
\(N=(N_i)_i\) consists of marks which, conditionally on \(P_0,E,E'\),
are independent. The law of \(N_i\) may depend on the signals, the
prefix of \(P_0\) and its symbol at \(i\). On \(I\) the marks are constant.
The choice of the mark laws on \(V\) is given in Section~\ref{sec:core}.

For \(a\in\{0,m\}\) sample \(P^1=(X^1,Y^1)\) and \(P^2=(X^2,Y^2)\)
independently from the conditional law of \(P_0\) given \(C_a\).
Following~\sz, we call these two samples \emph{returns}. We encode
\(00,01,10,11\) by \(0,1,2,3\), respectively. Let \(D=D_i^a\)
be the conditional law of the two current symbols given the signals
and the prefixes of both returns. In this definition we average over
the record. As both returns have the same union, the support of \(D\)
is contained in the set of ten atoms
\[
 \mathcal T=\{(0,0)\}\cup\{1,2,3\}^2 .
\]
For \(j,k\in\{1,2\}\) the event consisting of \((0,0)\) and \((j,k)\)
is the event that one of the four cross unions misses \(i\).
Consequently the average of their four conditional entropies is
\[
 F(D)=\frac14\sum_{j,k=1}^2 h(D_{00}+D_{jk}).
\]

Write \(W^1,W^2\) for the mark laws at the two prefixes, viewed as
functions of the current symbol. Fix a positive reference law \(\mu_i\)
on the mark space, independent of the prefixes. Put
\[
 \kappa_{jk}=\sum_z \frac{W^1(z\mid j)W^2(z\mid k)}{\mu_i(z)} .
\]
We use only constructions with positive overlaps \(\kappa_{jk}\).
In the unmarked experiment set \(\kappa_{jk}=1\).

The constants used to combine the two experiments are
\begin{equation}\label{eq:constants}
 B=0.765,\qquad \gamma=0.123628,\qquad
 \gamma_m=0.13507492448,\qquad w=1-\frac{\gamma}{\gamma_m}.
\end{equation}
Define the scores
\begin{align}
 S_i^a&=\E\left[F(D)-BH(D)-B\sum_{(j,k)\in\mathcal T}
              D_{jk}\ln\kappa_{jk}\right]+(3B-1)e_i,\label{eq:score}\\
 \Sc_i&=(1-w)S_i^m+wS_i^0,\qquad
 S_J=\E_{\ord}\sum_{i\in J}\Sc_i\quad(J=V,I).\nonumber
\end{align}
The logarithmic term allows the use of marks. We recall the proof
of the upper estimate to make explicit the freedom in choosing them.

\begin{mylemma}[Shao and Zhou~{\cite[Section 2]{SZ}}]\label{lem:upper}
For any choice of mark laws as above,
\begin{equation}\label{eq:upper}
 S_V+S_I\le B(H_Z-H_0)+\frac12(\HH-H_0).
\end{equation}
\end{mylemma}
\begin{proof}
Fix the public choices. The two prefixes determine the prefix of
each cross union. By the chain rule, \(\sum_i\E F(D_i^a)\) is at most
the average entropy of the four cross unions given \(E,E'\).
Two use the same signal, and hence have entropy at most \(H_0\).
The remaining two have entropy at most \(\HH\).

For the marked experiment write \(D_4=(P^1,P^2)\) and \(S=(E,E')\).
Expanding \(H(D_4,C_m\mid S)\) in two ways and using conditional
independence of the returns gives
\begin{align*}
 H(D_4\mid S)
 &=2H(P_0\mid S)+2H(C_m\mid P_0,S)-H(C_m\mid S)-H(C_m\mid D_4,S)\\
 &=4H_0-H_Z+2H(N\mid P_0,S)-H(N\mid C_0)-H(N\mid D_4,S).
\end{align*}
For the last two entropies use the cross-entropy upper bounds
associated with the products, over \(i\), of the respective laws
\[
 \mu_i(z),\qquad
 \frac{W^1(z\mid j)W^2(z\mid k)}{\mu_i(z)\kappa_{jk}},
\]
where \(j,k\) are the two observed symbols. The terms in \(\ln\mu_i\)
cancel. Each return has the same joint law with \(N,S\) as the
original pair. Therefore the two terms from the kernels add up
to \(2H(N\mid P_0,S)\). It follows that
\[
 \sum_i\E\left[H(D_i^m)+\sum_{j,k}D_{jk}\ln\kappa_{jk}\right]
 \ge 4H_0-H_Z .
\]
Here we used \(H(D_4\mid S)=\sum_i\E H(D_i^m)\). The same argument
with constant marks gives the unmarked estimate. Substitution in
\eqref{eq:score} and averaging prove the lemma.
\end{proof}

\subsection{The two lower estimates}
The core and the tail will be compared using the same correction.
Within each signal class, process the coordinates of \(I\) in reverse
reading order. At coordinate \(i\), replace a member \(A\) by
\(A\cup\{i\}\) if this set is absent from the current family. Denote by
\(U,W\) the vectors of missing bits on \(I\) after shifting \(X,Y\),
respectively. Let
\[
 Z=(X\cup Y)_V,\qquad L=(X\cup Y)_I,\qquad D_U=H(U\mid E).
\]
Thus \(L\) is taken before shifting. Put
\begin{align}
 \Delta&=H(U,W\mid Z,E,E')-H(L\mid Z,E,E'),\nonumber\\
 A&=\Delta-(1-c)D_U-cT .\label{eq:shift}
\end{align}
A shift is a bijection onto the new family. In particular \(X\) is
determined by \(E,X_V,U\), and conversely \(X\) determines \(X_V,U\)
given \(E\). By independence and the chain rule,
\begin{equation}\label{eq:identity}
 H(X_V\mid E,U)=H_0-D_U,\qquad
 H_Z=H(Z\mid E,E',U,W)+2D_U-\Delta .
\end{equation}

Set \(\rho=0.000344\). The next two propositions correspond to
(2.3) and (2.4) of~\sz, where the value of \(\rho\) was \(0.000002\).
The terms involving \(A\) will cancel, so no estimate of the sign
of \(A\) is required.

\begin{myproposition}\label{prop:core}
There are mark laws on \(V\) such that
\begin{equation}\label{eq:core}
 S_V\ge \rho(H_0-T)-\gamma(H_Z-H_0+A).
\end{equation}
\end{myproposition}

\begin{myproposition}\label{prop:tail}
For these experiments, with constant marks at the coordinates of \(I\),
\begin{equation}\label{eq:tail}
 S_I\ge \rho T+\gamma A .
\end{equation}
\end{myproposition}

\begin{proof}[Proof of Theorem~\ref{th:main} assuming Propositions~\ref{prop:core} and~\ref{prop:tail}]
Adding \eqref{eq:core} and \eqref{eq:tail} cancels both \(A\) and \(T\).
Lemma~\ref{lem:upper} and \eqref{eq:cap} then give
\begin{align*}
 \rho H_0
 &\le (B+\gamma)(H_Z-H_0)+\tfrac12(\HH-H_0)\\
 &\le K(\HH-H_0),\qquad K=B+\gamma+\tfrac12=1.388628 .
\end{align*}
Since \(H_0=t\ln n>0\), we have \(\rho\le K(1-t)\) whenever
\(0<t\le1\) and \(tp_*\le p\). If \(p_*\le p\), we may take \(t=1\),
a contradiction. Hence \(p_*>p\), and we may take \(t=p/p_*\).
Rearranging gives
\[
 p_*\ge \frac{pK}{K-\rho}
     =\frac{701604297}{1735355000}>0.4043 .\qedhere
\]
\end{proof}

\section{Pairing in conditional families}\label{sec:pair}

We recall the pairing argument of~\cite[Section 3]{SZ}, based on
Reimer's disjoint intervals~\cite{Reimer}. It is useful to give the
argument since two different ways of conditioning will give rise to
two different coefficients in the proof of Proposition~\ref{prop:core}.

\begin{mylemma}[Shao and Zhou~{\cite[(3.1)]{SZ}}]\label{lem:pair}
Let \(X\) be uniform on a finite nonempty union-closed family
\(\mathcal G\) on a finite ground set. For any reading order let
\(q_i=\PP(X_i=0\mid X_{<i})\). Then
\[
 \ln|\mathcal G|
 \le\sum_i J\big(\PP(X_i=1),\E u(q_i)\big).
\]
\end{mylemma}
\begin{proof}
Shift all the coordinates in reverse reading order. At each step the
current family \(\mathcal H\) is union-closed. Indeed, if either of
two rows moves, the union of their images is the old union with the
current coordinate added. If both stay and miss the coordinate, both
enlargements were present, so the enlarged union was also present and
the old union stays. The case where the old union already contains
the coordinate is immediate.

We also have \(A\cup D\in\mathcal H\) for \(A\in\mathcal H\) and
\(D\in\mathcal G\). This holds initially. To see that it persists
through a shift at \(i\), it suffices to consider a stationary row
\(A\) and an original row \(D\) both missing \(i\). In that case
\(A\cup\{i\}\) was present before the shift. By induction the same
holds for \((A\cup D)\cup\{i\}\), so \(A\cup D\) stays.

Denote the final image of \(A\in\mathcal G\) by \(A^\uparrow\).
If \(D\in\mathcal G\) and \(D\subseteq A^\uparrow\), then \(D\subseteq A\).
Otherwise, working backwards, there would be a move from \(A'\)
to \(A'\cup\{i\}\) with \(D\subseteq A'\cup\{i\}\) and \(i\in D\).
The destination \(A'\cup D\) was already present, a contradiction.
It follows that the intervals \([A,A^\uparrow]\) are pairwise disjoint.

Under the product measure with inclusion probabilities \(r_i\in(0,1)\),
the mass of this interval is
\(\prod_{i\in A}r_i\prod_{i\notin A^\uparrow}(1-r_i)\).
The geometric mean of the masses is at most \(1/|\mathcal G|\).
At the shift of \(i\), earlier coordinates are unchanged. Within
any fixed prefix, each row left missing \(i\) has a distinct partner
which already contained \(i\). Consequently the fraction left missing
is at most \(u(q_i)\). Taking negative logarithms gives
\[
 \ln|\mathcal G|\le
 \sum_i\big[-\PP(X_i=1)\ln r_i-\E u(q_i)\ln(1-r_i)\big].
\]
Minimizing separately in the \(r_i\) proves the result by \eqref{eq:J}.
\end{proof}

\subsection{The information supplied by a label}
We return to the setting of Section~\ref{sec:entropy}. Given \(E,U\),
the row \(X_V\) is uniform on a union-closed family. Indeed the
shifted family is union-closed, and prescribing \(U\) fixes all the
tail coordinates. Fix a reading order \(\pi\) and \(i\in V\). Define
\[
 x=\PP(X_i=0\mid E,U,X_{<i}),\qquad
 y=\PP(Y_i=0\mid E',W,Y_{<i}).
\]
Write \(\mathcal L=(E',Y_{<i})\) and \(\mathcal H=(E,E',U,W,Z_{<i})\).
The two numbers
\[
 (v,\beta)=\E[(x,u(x))\mid\mathcal H,Y_{<i}]
\]
describe the first row when the past of the second row and the union
prefix are known. We call this pair the mask. We suppress \(i\) in
the local notation
\begin{align*}
 Q&=\E[y\mid\mathcal L],&
 p_i&=\PP(X_i=1),&m&=\E y=1-p_i\ge s,\\
 b&=\E u(y)\le p_i,& e'&=\E h(y),& e&=\E h(Q)=e_i .
\end{align*}
In particular \(Q\) has the law of \(Q_i\). The moment \(b\) here
is the moment of the predictor \emph{with} the label. In the notation
of~\sz\ it is \(b'_i\).

\begin{mylemma}[Shao and Zhou~{\cite[(3.3)]{SZ}}]\label{lem:mask}
Conditionally on \(\mathcal L\), \(y\) and \((v,\beta)\) are independent.
Moreover,
\begin{equation}\label{eq:mask}
 \E[(v,\beta)\mid\mathcal L]=(m,b),\qquad
 \E[h(v)\mid\mathcal L]\ge e',\qquad 0\le\beta\le u(v).
\end{equation}
\end{mylemma}
\begin{proof}
Once \(E',Y_{<i}\) are given, \(W\) is independent of
\((E,X,U,Z_{<i})\). Hence \(W\) can be omitted from the conditioning
that defines the mask. This proves the independence, as \(y\) is
determined by \(\mathcal L,W\). The first equality follows from the
tower property and independence of the two rows. The last two
inequalities follow from concavity of \(h\) and \(u\), respectively.
\end{proof}

\subsection{Two applications of Lemma~\ref{lem:pair}}
Put \(H'=H_0-D_U=\sum_{i\in V}e'_i\) and \(J_i=J(p_i,b)\).
The first application, conditionally on \(E,U\), gives by concavity
\begin{equation}\label{eq:firstpair}
 H'\le\sum_{i\in V}J_i .
\end{equation}
For the second, give the entire second row on \(V\) and the union
on \(V\). In other words, condition on
\(\mathcal D=(E,E',U,W,Y_V,Z)\). This prescribes the coordinates
of \(X_V\) where \(Y_i=0\), leaving a uniform union-closed section.
Let
\[
 \hat x=\PP(X_i=0\mid\mathcal D,X_{<i}),\quad
 v_*=\PP(X_i=0\mid\mathcal D),\quad
 b_{\pi,*}=\E[u(\hat x)\mid\mathcal D].
\]
Define
\[
 C_i(\pi)=\E\big[\one_{\{Y_i=1\}}J(1-v_*,b_{\pi,*})\big].
\]
Lemma~\ref{lem:pair} bounds \(H(X_V\mid\mathcal D)\) by
\(\sum_{i\in V}C_i(\pi)\). The remaining part of \(H'\) equals
\(H(Z\mid E,E',U,W,Y_V)\). Indeed the second row is independent of
the first one and \(Z\) is a function of both rows. At coordinate
\(i\), \(Y_i=1\) determines the union bit. When \(Y_i=0\), its
entropy given the preceding union bits and the second row is \(h(v)\).
The second application therefore gives
\begin{equation}\label{eq:secondpair}
 H'\le\sum_{i\in V}\{\E[yh(v)]+C_i(\pi)\}.
\end{equation}

The following bounds will allow us to change the reading order in
part of the last sum. Set \(j(v)=J(1-v,u(v))\), so that
\[
 j(v)=
 \begin{cases}
 h(v)&(0\le v\le1/2),\\
 2(1-v)\ln2&(1/2\le v\le1).
 \end{cases}
\]
In particular \(j\) is concave.

\begin{mylemma}[Shao and Zhou~{\cite[(3.5)]{SZ}}]\label{lem:two}
For every second order \(\sigma\) of \(R\),
\begin{align*}
 C_i(\pi)&\le A_i(\pi):=\E[(1-y)J(1-v,\beta)],\\
 C_i(\pi)&\le D_i^*(\sigma):=\E_{\sigma}[(1-y)j(v)].
\end{align*}
In the last expression we compute the predictors and the mask in the
fixed order \(\sigma\) and average only over the rows and signals.
\end{mylemma}
\begin{proof}
On \(Y_i=1\), condition down from the full information \(\mathcal D\)
to \(\mathcal H,Y_{<i},Y_i\). The conditional mean of \(v_*\) is \(v\).
To estimate the mean of \(b_{\pi,*}\), first average \(\hat x\)
given \(E,U,X_{<i},E',W,Y_V\). This gives \(x\) by independence.
Concavity of \(u\), followed by conditioning down, bounds the mean
of \(b_{\pi,*}\) by \(\beta\). The first assertion follows from
concavity and monotonicity of \(J\).

For the second assertion, first use \(b_{\pi,*}\le u(v_*)\).
The resulting bound only involves \(v_*\) and \(Y_i\), which are
independent of the choice of order. Condition down in order \(\sigma\)
and use the concavity of \(j\).
\end{proof}

Finally, given \(\mathcal H,Y_{<i}\), the two current bits are
independent with absence probabilities \(v,y\). Consequently
\begin{equation}\label{eq:jensen}
 H(Z_i\mid\mathcal H)\ge\E h(yv).
\end{equation}
This is the case of zero exchange parameter in~\cite[(3.6)]{SZ}.
We shall not need the additional term in that inequality.

\section{Averaging over the order of exposure}\label{sec:cost}

Our aim in this section is to assign a quantity \(\K_i\) to each
\(i\in V\) in such a way that
\begin{equation}\label{eq:cost}
 \E_{\ord}\sum_{i\in V}(ce_i-\K_i)\le H_Z-H_0+A .
\end{equation}
The direction of this inequality is important. If we can bound
\(\Sc_i+\gamma(ce_i-\K_i)\) from below by \(\rho e_i\) on average,
then \eqref{eq:cost} gives Proposition~\ref{prop:core}.

\subsection{The coefficient of the second pairing inequality}
We take
\[
 \lambda=0.3102026,\qquad \delta=0.1073871,\qquad
 \theta=0.462,\qquad
 \lambda_i=\begin{cases}
 \lambda&i\in M,\\
 \lambda-\delta&i\in R.
 \end{cases}
\]
For \(i\in V\), put
\[
 K_i^0=(1+c-\theta-\lambda_i)e'_i+\lambda_i J_i+
       \theta\{\E[yh(v)]+C_i(\pi)\}-\E h(yv).
\]
Using \eqref{eq:firstpair} with weight \(\lambda-\delta\) and
\eqref{eq:secondpair} with weight \(\theta\), then summing
\eqref{eq:jensen}, gives
\begin{equation}\label{eq:basecost}
 \sum_{i\in V} K_i^0\ge
 (1+c)H'-H(Z\mid E,E',U,W)+\delta A_M,
 \qquad A_M=\sum_{i\in M}(J_i-e'_i).
\end{equation}
Indeed, restoring \(\lambda\) on \(M\) adds exactly \(\delta A_M\).
The quantity \(A_M\) is independent of the order of \(R\) and is
nonnegative by Lemma~\ref{lem:pair} after all of \(R\) has been read.

This calculation works with any common \(\theta\ge0\). Since
\eqref{eq:secondpair} is a sum inequality, we cannot infer the same
conclusion by multiplying its individual summands by different
coefficients. In particular, we use \(0.462\) both on \(M\) and on
\(R\), in place of \(0.42\) in~\sz.

\subsection{The suffix estimate}
To make use of \(A_M\), we recall the averaging argument of
\cite[(3.7)]{SZ}. Set
\[
 (z_0,a_0)=(0.30,0.0501),\qquad (z_1,a_1)=(0.475,0.0621)
\]
and, for \(o=0,1\), let
\[
 G_o(q)=\one_{\{q<z_o\}}
        \big[-(1-q)\ln(1-z_o)-q\ln z_o-h(q)\big].
\]
This is a convex function, since the affine part is tangent to \(h\)
at \(z_o\). For \(i\in R\) choose \(j=0\) if \(b\le0.24\) and \(j=1\)
otherwise. Define
\begin{equation}\label{eq:suffixdefs}
 P_i^*=e'_i+p\ln(1-z_j)+b\ln z_j+a_j,\qquad
 g_i=\min_{o=0,1}\{\E G_o(Q)-a_o\}.
\end{equation}
The index \(j\) is determined by the error with the label. The
minimizer in \(g_i\) is determined by the ordinary predictor and need
not equal \(j\).

\begin{mylemma}[Shao and Zhou]\label{lem:suffix}
If \(T_i\) is the clock of \(i\in R\), then
\[
 \E_{\ord}\sum_{i\in R}
 \left[\min(5T_i,1)P_i^*+
 5(1-T_i)\one_{\{T_i<1/5\}}g_i\right]\le A_M .
\]
\end{mylemma}
\begin{proof}
For \(0\le q\le1\) direct maximization gives
\[
 \max_{0\le d\le u(q)}\{J(1-q,d)+d\ln z_j\}
 =-(1-q)\ln(1-z_j)-G_j(q).
\]
In fact the unconstrained optimum is \(d=(1-q)z_j/(1-z_j)\).
For \(q<z_j\) the upper constraint \(d\le q\) is active.

Fix a time \(v_0\) and let \(S\) be the set already read at this time.
Apply Lemma~\ref{lem:pair} to the remaining coordinates given
\(E,U,X_S\). For an unread \(i\in R\), let
\(q=\PP(X_i=0\mid E,U,X_S)\) and \(d=\E[u(x)\mid E,U,X_S]\)
for the eventual order of exposure. We have \(d\le u(q)\).
After averaging, the contribution of \(i\) to the excess of entropy
over the pairing bound is at least
\[
 P_i^*+\E G_j(q)-a_j .
\]
Here we used \(p_i\le p\) and \(\E d=b\). By convexity,
\[
 \E G_j(q)-a_j\ge
 \min_{o=0,1}\{\E G_o(\PP(X_i=0\mid E,X_S))-a_o\}.
\]
The right hand side depends on \(S\), independently of the order
still to be chosen. On \(M\) we may use the bounds \(J_i\) by
concavity. The excess on the unread part of \(R\) is thus at most
\(A_M\).

Write \(P(v)=\sum_{i\in R}\E_{\ord}[P_i^*\mid T_i=v]\), and
similarly define \(g(v)\) from \(g_i\). Given that \(i\) is unread
at \(v_0\), the set of preceding coordinates at time \(v_0\) has
the same law as the prefix of \(i\) with \(T_i=v_0\). We obtain
\[
 \int_{v_0}^1 P(v)\,dv+(1-v_0)g(v_0)\le A_M .
\]
Averaging \(v_0\) uniformly on \([0,1/5]\) proves the assertion.
\end{proof}

\subsection{Changing the order in one term}
When \(T_i<1/5\), round \(5T_i\) to the two neighbouring points of
\(\{0,1/2,1\}\) with conditional mean \(5T_i\). At the resulting
early node \(l\) put \(f=l\delta\), \(d=(5-l)\delta\).
At the late node \(T_i\ge1/5\) put \(f=\delta\), \(d=0\).
The remaining coefficients are given in Table~\ref{tab:nodes}.
They are those of~\sz. On \(M\) all five coefficients
\(f,d,t_*,\xi,\nu\) are zero.

\begin{table}[htbp]
\caption{The random choice at a coordinate of \(R\). The probabilities
are unconditional and result from integrating the rounding weights.}
\label{tab:nodes}
\centering
\begin{tabular}{lrrrr}
\toprule
Node & Probability & \(t_*\) & \(\xi\) & \(\nu\)\\
\midrule
Late & \(0.80\) & \(0\) & \(0\) & \(0.0225\)\\
Early \(0\) & \(0.05\) & \(0.01206\) & \(0.20\) & \(0\)\\
Early \(1/2\) & \(0.10\) & \(-0.00161\) & \(0.08\) & \(0\)\\
Early \(1\) & \(0.05\) & \(-0.00884\) & \(0\) & \(0\)\\
\bottomrule
\end{tabular}
\end{table}

Define \(\K_i\) by making the following two changes to \(K_i^0\).
First add \(-fP_i^*-dg_i+t_*\) on \(R\). Second, on the whole
core, replace \(\theta C_i(\pi)\) by
\begin{equation}\label{eq:replacement}
 (\theta-\xi)A_i(\pi)+\nu D_i^*(\pi).
\end{equation}

\begin{mylemma}\label{lem:cost}
The quantities \(\K_i\) satisfy \eqref{eq:cost}.
\end{mylemma}
\begin{proof}
On the early clocks the conditional means of \(f,d\) are
\(5T_i\delta,5(1-T_i)\delta\), respectively. Also \(\E_{\ord}t_*=0\).
By Lemma~\ref{lem:suffix} the first change decreases the expected
sum by at most \(\delta A_M\).

On \(M\) the second change only increases the cost by Lemma~\ref{lem:two}.
For \(i\in R\), let \(\sigma\) be a fresh order sampled from the law of
the order given that \(i\) is late. Since \(0\le\xi\le\theta\),
\[
 \theta C_i(\pi)\le(\theta-\xi)A_i(\pi)+\xi D_i^*(\sigma).
\]
Now \(0.05(0.20)+0.10(0.08)=0.80(0.0225)=0.018\). It follows that
\[
 \E_{\ord}[\xi D_i^*(\sigma)]
 =0.018\,\E_{\ord}[D_i^*(\pi)\mid T_i\ge1/5]
 =\E_{\ord}[\nu D_i^*(\pi)] .
\]
Thus \eqref{eq:replacement} is justified after averaging. Combining
with \eqref{eq:basecost} gives
\begin{align*}
 \E_{\ord}\sum_{i\in V}(ce_i-\K_i)
 &\le c(H_0-T)-(1+c)(H_0-D_U)+H(Z\mid E,E',U,W)\\
 &=H_Z-H_0+A
\end{align*}
by \eqref{eq:shift} and \eqref{eq:identity}.
\end{proof}

\section{Prices depending on the prediction error}\label{sec:price}

Fix the order, a coordinate \(i\in V\) and its node. If \(d>0\), let
\(o\) attain the minimum defining \(g_i\) in \eqref{eq:suffixdefs}.
When \(d=0\) the choice of \(o\) is immaterial. We seek a function
\(P\) of the ordinary predictor with
\begin{equation}\label{eq:goalprice}
 \K_i\le \E[P(Q)-dG_o(Q)] .
\end{equation}
This particular form retains the contribution of the suffix estimate
in the comparison of Section~\ref{sec:core}.

We first describe what is fixed when choosing \(P\). The number
\(e=\E h(Q)\) selects an entropy interval \([\ell,r]\). We divide
the range \([0,p]\) of \(b\) into bands and use the band
\([b_0,b_1]\) containing \(b\). On \(R\) we split at \(0.24\) so
that the index \(j\) in \eqref{eq:suffixdefs} is fixed throughout
each band. At a shared endpoint choose the lower band, using the
formula for that band on its closure. We choose one price for the
entire band. This choice is made before either of the two random
rows is observed.

\subsection{An inequality at a single coordinate}
Put
\[
 a=\frac{p}{p+(b_0+b_1)/2},\qquad T_a(b)=-p\ln a-b\ln(1-a).
\]
By \eqref{eq:J}, \(J_i\le J(p,b)\le T_a(b)\), with equality in the
second inequality at the midpoint. For a parameter \(\alpha\ge0\), set
\begin{align}
 R(b)&=1+c-\theta-\lambda_i-f-\alpha(s-b),\nonumber\\
 C(b)&=\lambda_i T_a(b)+da_o+t_*+
        f[-p\ln(1-z_j)-b\ln z_j-a_j],\label{eq:affine}\\
 \Psi_y(v,\beta)&=h(yv)-[\theta y+\alpha(y-u(y))]h(v)\nonumber\\
 &\hspace{25mm}-(1-y)\big[(\theta-\xi)J(1-v,\beta)+\nu j(v)\big].
 \nonumber
\end{align}
The letter \(R\) in \(R(b)\) denotes an affine function. A term with
coefficient zero is omitted.

\begin{mylemma}[Adapted from~{\cite[(4.2)]{SZ}}]\label{lem:local}
For every \(\alpha\ge0\),
\begin{equation}\label{eq:local}
 \K_i+d\E G_o(Q)\le R(b)e'+C(b)-\E\Psi_y(v,\beta).
\end{equation}
\end{mylemma}
\begin{proof}
For \(\alpha=0\), substitute \eqref{eq:suffixdefs} and
\eqref{eq:replacement} into the definition of \(\K_i\) and use
\(J_i\le T_a(b)\). Increasing \(\alpha\) from zero changes the
right hand side by
\[
 \alpha\big(\E[(y-u(y))h(v)]-(s-b)e'\big).
\]
Since \(y-u(y)\ge0\), conditional independence and Lemma~\ref{lem:mask}
give
\begin{align*}
 \E[(y-u(y))h(v)]
 &=\E\big[\E[y-u(y)\mid\mathcal L]\,\E[h(v)\mid\mathcal L]\big]\\
 &\ge(m-b)e'\ge(s-b)e'.
\end{align*}
This proves the assertion.
\end{proof}

The last proof holds separately at each coordinate, so we can vary
\(\alpha\) while keeping \(\theta\) fixed. We use \(\alpha=0.18\)
on \(R\). On \(M\), depending on the entropy interval, the values are
\[
 0.09,\quad 0.10,\quad 0.11,\quad 0.115,\quad 0.14,\quad 0.18 .
\]
For every band we check that \(R(b_0),R(b_1)\ge0\).

\subsection{Rounding the conditional probability}
Choose a finite grid \(\mathcal Y\subset[0,1]\) containing \(0,1/2,1\).
Given \(y\), let \(Y^\sharp\) be a random choice of its two neighbouring
grid points with mean \(y\), using independent randomness. A grid
point stays where it is. Since \(u\) is affine between consecutive
grid points,
\[
 \E[Y^\sharp\mid\mathcal L]=Q,\qquad
 \E[u(Y^\sharp)\mid y]=u(y).
\]
For \(t\in\mathcal Y\) let \(\hh(t)\) be the largest value at \(t\)
of the tangents to \(h\) at the midpoints of the incident grid cells.
On each cell both endpoint values dominate the same tangent. Therefore
\(h(y)\le\E[\hh(Y^\sharp)\mid y]\). For fixed \(v,\beta\), the map
\(y\mapsto\Psi_y(v,\beta)\) is concave on either half of the unit
interval. It follows that
\begin{equation}\label{eq:round}
 e'\le\E\hh(Y^\sharp),\qquad
 \E\Psi_y(v,\beta)\ge\E\Psi_{Y^\sharp}(v,\beta).
\end{equation}
Rounding preserves conditional independence of the predictor and the mask.

\subsection{A finite sufficient condition}
We extend the common mask argument for \(M\) in~\cite[Section 4]{SZ}
to all the nodes of the core. In particular we retain the terms
with coefficients \(\xi,\nu,f,d\) on \(R\). Fix a knot \(t_c\in(1/2,1)\).
Let \(P\) be continuous and piecewise
affine with knots \(0,1/2,t_c,1\), concave on \([0,t_c]\).
The slope is allowed to increase at \(t_c\).
For a probability law \(\pi\) on \(\mathcal Y\), write \(q_\pi=\E_\pi Y^\sharp\)
and \(u_\pi=\E_\pi u(Y^\sharp)\). Consider the following finite
collection of laws.
\begin{itemize}
 \item All point masses at the grid points.
 \item For each \(y_0<t_c<y_1\) in the grid, the unique law on
 \(\{y_0,y_1\}\) of mean \(t_c\).
\end{itemize}
When testing a law \(\pi\) we use a lower supporting plane in the
two variables describing the mask. Only the inequality below is
required of this plane.

\begin{myproposition}\label{prop:price}
Suppose \(R\ge0\) on \([b_0,b_1]\) and there are common coefficients
\(n_0\ge n_1\) and \(w_0,w_1\ge0\) with the following property.
For every law \(\pi\) in the collection there exist \(k,D,L\),
with \(D\ge0\), such that
\begin{equation}\label{eq:plane}
 \E_\pi\Psi_{Y^\sharp}(v,\beta)\ge k+Dv-L\beta
 \qquad(0\le v\le1,\ 0\le\beta\le u(v))
\end{equation}
and, for both \(i=0,1\),
\begin{equation}\label{eq:band}
 \begin{split}
 k+Ds-Lb_i-C(b_i)-R(b_i)\E_\pi\hh(Y^\sharp)+P(q_\pi)
 \ \ge\ n_i(u_\pi-b_i)+w_i(q_\pi-s).
 \end{split}
\end{equation}
Then \eqref{eq:goalprice} holds for every \(b\in[b_0,b_1]\) with
the specified parameters.
\end{myproposition}
\begin{proof}
Write \(b=(1-\omega)b_0+\omega b_1\), where \(0\le\omega\le1\),
and denote linear interpolation with these weights by a bar.
For each tested law the same plane occurs at the two endpoints.
By \eqref{eq:affine} the left hand side of \eqref{eq:band} is affine
in \(b_i\). Interpolation of the right hand side gives
\[
 \bar n(u_\pi-b)+\bar w(q_\pi-s)+
 \omega(1-\omega)(n_0-n_1)(b_1-b_0).
\]
The last summand is nonnegative. This is the reason for the
constraint on \(n_0,n_1\).

Fix a value of \(\mathcal L\) of positive probability, and let \(\chi\)
be the conditional law of \((v,\beta)\) at this value. By
Lemma~\ref{lem:mask} and \(D\ge0\), the integral of the right hand
side of \eqref{eq:plane} against \(\chi\) equals \(k+Dm-Lb\),
which is at least \(k+Ds-Lb\). Hence for each tested law
\begin{equation}\label{eq:vertex}
 \begin{split}
 \E_{\pi\otimes\chi}\Psi_{Y^\sharp}(v,\beta)-C(b)
 -R(b)\E_\pi\hh(Y^\sharp)+P(q_\pi)
 \ \ge\ \bar n(u_\pi-b)+\bar w(q_\pi-s).
 \end{split}
\end{equation}
The plane coefficients, which were allowed to depend on \(\pi\),
have disappeared.

The difference between the two sides of \eqref{eq:vertex} is concave
in \(\pi\) on each of the polytopes \(q_\pi\le t_c\) and \(q_\pi\ge t_c\)
in the probability simplex. Indeed, the only term that is not
affine in the law is \(P(q_\pi)\). Off the cutting hyperplane any
law with at least two positive masses admits a small perturbation in
both directions preserving total mass. On the hyperplane any law
with at least three positive masses admits such a perturbation
preserving also the mean. Every vertex therefore belongs to the
collection tested above. This proves \eqref{eq:vertex} for every
law \(\pi\) on \(\mathcal Y\).

Take \(\pi\) to be the conditional law of \(Y^\sharp\) given
\(\mathcal L\). Its mean is \(Q\), and the conditional joint law
is \(\pi\otimes\chi\). Upon averaging over \(\mathcal L\), we have
\(\E u_\pi=b\) and \(\E q_\pi=m\). The right hand side of
\eqref{eq:vertex} thus averages to \(\bar w(m-s)\ge0\).
By \eqref{eq:round}, \(R(b)\ge0\) and Lemma~\ref{lem:local},
\[
 \E P(Q)\ge R(b)e'+C(b)-\E\Psi_y(v,\beta)
           \ge\K_i+d\E G_o(Q).
\]
This is the desired bound.
\end{proof}

\begin{myremark}
The conditional mean \(u_\pi\) in the proof need not equal \(b\)
at an individual history. The multipliers \(n_i\) may have either sign
because the discrepancy disappears upon averaging. This would fail
if the price or the band were chosen using the sampled history.
\end{myremark}

\subsection{Verification of the planes}
There is still a continuum of inequalities in \eqref{eq:plane}. The
following elementary observation allows us to check a plane by
one-dimensional interpolation. Fix \(\pi\), write \(q=q_\pi\), and put
\[
 a=(\theta-\xi)(1-q),\qquad r=\theta q+\alpha(q-u_\pi),\qquad
 g(v)=\min_{0\le\beta\le u(v)}\{L\beta-aJ(1-v,\beta)\}.
\]
Minimizing over \(\beta\) shows that \eqref{eq:plane} is equivalent to
\begin{equation}\label{eq:oned}
 \E_\pi h(Y^\sharp v)+g(v)+ah(v)-Dv
 \ \ge\ k+(r+a)h(v)+\nu(1-q)j(v)
 \qquad(0\le v\le1).
\end{equation}

\begin{mylemma}\label{lem:triangle}
For \(a\ge0\) and \(L\in\mathbb R\), \(g+ah\) is concave on
\([0,1/2]\) and on \([1/2,1]\). For every \(0<z'<1\),
\begin{equation}\label{eq:tangent}
 g(v)\ge a(1-v)\ln(1-z')+u(v)\min\{0,L+a\ln z'\}.
\end{equation}
\end{mylemma}
\begin{proof}
For \(a=0\) we have \(g(v)=u(v)\min\{0,L\}\).
Suppose \(a>0\). The derivative with respect to \(\beta>0\) of the
expression being minimized is
\[
 L-a\ln\left(1+\frac{1-v}{\beta}\right).
\]
If \(L\le a\ln2\), the minimum is attained at \(u(v)\). In this
case \(g(v)=Lv-ah(v)\) on the left half, and
\(g(v)=(L-2a\ln2)(1-v)\) on the right half.

If \(L>a\ln2\), put \(z=\exp(-L/a)<1/2\).
The minimizing value is the smaller of \(u(v)\) and
\((1-v)z/(1-z)\). Hence
\[
 g(v)=\begin{cases}
 Lv-ah(v)&0\le v\le z,\\
 a(1-v)\ln(1-z)&z\le v\le1 .
 \end{cases}
\]
The two derivatives agree at \(z\). Adding \(ah(v)\) therefore
gives a linear piece followed by a concave piece with matching
derivative. Finally \eqref{eq:J} gives
\(J(1-v,\beta)\le-(1-v)\ln(1-z')-\beta\ln z'\).
Minimizing the resulting affine function of \(\beta\) proves
\eqref{eq:tangent}.
\end{proof}

Take a second grid, for \(v\), containing \(0,1/2,1\).
The left hand side of \eqref{eq:oned} is concave on each half by
Lemma~\ref{lem:triangle}. We interpolate lower bounds for it at
the grid points, using \(g(0)=g(1)=0\) and \eqref{eq:tangent}
at the interior points. On the right hand side we use upper bounds
from the midpoint tangents to \(h\) as in \eqref{eq:round}.
For \(j\) use the same bounds on the left half and its affine formula
on the right half. All the coefficients of the upper bounds are
nonnegative. Comparing the two interpolants at the grid points
thus suffices for \eqref{eq:oned} on the entire interval.

For a two-point law we may take the corresponding convex combination
of the planes for its two atoms. This always gives \eqref{eq:plane},
but may fail \eqref{eq:band}. Whenever that happens the certificate
supplies a separate plane for the two-point law. In particular no
assumption about the sufficiency of the point masses alone is needed.

\section{Comparison with the returns}\label{sec:core}

We now prove Proposition~\ref{prop:core}. Here \(x,y\) denote the
two \emph{ordinary} predictors in a single return. They are independent
copies of \(Q\), since a single return, jointly with the signals, has
the same law as the initial pair. The predictors in two different
returns need not be independent.

\subsection{The comparison on ten atoms}
Fix the entropy interval \([\ell,r]\) containing \(e_i\), taking the
first applicable interval at a common endpoint. A grid for the two
predictors partitions \([0,1]^2\) into rectangles. The rectangle
containing \((x,y)\) selects a template \(j\), consisting of three
four-vectors \(L_j,f_j,w'_j\) indexed by the symbols \(0,1,2,3\).
We include any additive shift in \(L_j\). Exchanging the order of the
two predictors interchanges symbols \(1\) and \(2\). The same rule is
used for both returns.

For completeness, the marks realizing these templates can be taken
to be binary. Suppose the range of all entries of \(w'_j\), enlarged
to contain zero, is \([-a_-,a_+]\). The finite test requires
\(a_-a_+<1\). Choose \(t_1>0\) so that \(t_1\ge a_-\) and
\(a_+t_1\le1\). Use a Bernoulli reference law of mean
\(r_1=t_1^2/(1+t_1^2)\), and let the probability of mark one on
symbol \(u\) be
\[
 r_1+w'_j(u)\sqrt{r_1(1-r_1)} .
\]
This lies in \([0,1]\). For templates \(j,k\) the resulting overlap
is \(\kappa_{uv}=1+w'_j(u)w'_k(v)>0\). When the mark vectors are
identically zero we may use a constant mark.

For every pair of templates, including equal templates, we require
the comparison of~\cite[(5.1)]{SZ}
\begin{equation}\label{eq:ten}
 F(D)-BH(D)-B\sum_{u,v}D_{uv}\ln\kappa_{uv}
 \ge\sum_{u,v}D_{uv}
 \left(\frac{L_j(u)+L_k(v)}2+f_j(u)f_k(v)\right)
\end{equation}
for every law \(D\) on \(\mathcal T\). We explain the finite
verification in Section~\ref{sec:checks}.

\begin{mylemma}\label{lem:ten}
Suppose \eqref{eq:ten} holds for an experiment \(a\). Write
\[
 L(x,y)=L_j\cdot\big(xy,x(1-y),(1-x)y,(1-x)(1-y)\big).
\]
Then \(S_i^a\ge \E L(x,y)+(3B-1)e_i\).
\end{mylemma}
\begin{proof}
Apply \eqref{eq:ten} conditionally on the signals and both prefixes,
then take expectations. A selected \(f_j(u)\) is a function of one
return and the public data. Given \(C_a\) the two values are independent
copies. The expectation of their product is therefore the expectation
of the square of a conditional mean. For the linear terms, first
average out the other return. Conditional on the remaining prefix
and the signals, the law of the current symbol is precisely the
four-vector in the statement. Inserting these facts in
\eqref{eq:score} proves the lemma.
\end{proof}

\subsection{A joint choice of price and rectangle bounds}
For a comparison with marks put \(g=\gamma_m\). On some intervals of
\(M\) we use constant marks at the coordinate in question and a common
bound for both experiments, in which case \(g=\gamma\).
In the notation of Section~\ref{sec:price} define
\begin{align*}
 D_g(x)&=(3B-1+gc)h(x)-g[P(x)-dG_o(x)],\\
 J_x(y)&=a_x(y-s)+A_x(h(y)-\ell)+C_x(r-h(y)).
\end{align*}
At the grid points take \(a_x,A_x,C_x\ge0\) and
\(A_x\le3B-1+g(c-d)\), and interpolate these coefficients linearly.
The grid contains the knots of \(P\).

\begin{mylemma}\label{lem:corner}
Suppose the hypotheses of Proposition~\ref{prop:price} and
Lemma~\ref{lem:ten} hold. Suppose further that for some \(q_0\ge0\)
and \(z_g\) the inequality
\begin{equation}\label{eq:corner}
 2L(x,y)+D_g(x)+D_g(y)
 \ge 2z_g+2q_0(x-s)(y-s)+J_x(y)+J_y(x)
\end{equation}
holds at the four corners of every rectangle, using the template of
that rectangle. Then
\[
 S_i^a+g(ce_i-\K_i)\ge z_g .
\]
\end{mylemma}
\begin{proof}
For fixed \(y\) subtract the right hand side of \eqref{eq:corner}
from the left. Within one rectangle all terms depending on \(x\)
are affine except
\[
 (3B-1+gc-A_y+C_y)h(x)+gdG_o(x).
\]
Below \(z_o\) the coefficient of \(h(x)\) reduces to
\(3B-1+g(c-d)-A_y+C_y\), which is nonnegative by the bound on \(A_y\)
and \(C_y\ge0\). At \(z_o\) both \(G_o\) and its derivative
vanish. The difference is therefore concave in \(x\), and likewise in
\(y\). Interpolation in each variable proves \eqref{eq:corner}
everywhere on the rectangle.

Now independence gives
\[
 \E J_x(y)=\E[a_x](m-s)+\E[A_x](e_i-\ell)+\E[C_x](r-e_i)\ge0
\]
and \(\E[(x-s)(y-s)]=(m-s)^2\). Upon averaging \eqref{eq:corner}
we obtain
\[
 z_g\le \E L(x,y)+(3B-1+gc)e_i-g\E[P(Q)-dG_o(Q)].
\]
Use Lemma~\ref{lem:ten} and \eqref{eq:goalprice} to conclude.
\end{proof}

The same price appears in \eqref{eq:band} and \eqref{eq:corner}.
Once the planes and the knots are fixed, both are linear inequalities
in the values of \(P\) at its knots and the remaining multipliers.
This is how we choose the prices. The final verification uses the
inequalities themselves and is independent of the method used to
find a solution.

\subsection{The clock average}
For a common comparison the mark at \(i\) is constant. The proof of
Lemma~\ref{lem:ten} works for either record, regardless of the marks
at other coordinates. Thus we may put \(z=z_\gamma\) in
\[
 \Sc_i+\gamma(ce_i-\K_i)\ge z .
\]
Otherwise we use the marked comparison with \(g=\gamma_m\) together
with an auxiliary lower bound on \(S_i^0\). More precisely, the unmarked
version of~\cite[(5.2)]{SZ} gives affine lower bounds \(S_i^0\ge a-te_i\)
on 15 intervals covering \([0.49,0.70]\). For each positive-length
intersection with \([\ell,r]\) evaluate the corresponding affine function
at both endpoints. Let \(v_0\) be the smallest of these values. These
closed pieces cover every marked interval. Since
\((1-w)\gamma_m=\gamma\), we have
\begin{equation}\label{eq:mixed}
 \Sc_i+\gamma(ce_i-\K_i)\ge z,\qquad
 z=(1-w)z_{\gamma_m}+wv_0 .
\end{equation}
For instance, on \(M\) the interval \([0.49,0.4925]\) uses a common
comparison, whereas the next interval \([0.4925,0.495]\) uses
\eqref{eq:mixed}.

The following is the first computer-assisted assertion. Details of
the verification are given in Section~\ref{sec:checks}.

\begin{mylemma}[Core certificate]\label{lem:corecert}
For the parameters above, the hypotheses of Proposition~\ref{prop:price}
and Lemmas~\ref{lem:ten} and~\ref{lem:corner} hold on a covering of
the ranges in \eqref{eq:regions} for \(M,R\). For each node and each
choice of the minimizing index \(o\), the resulting value of \(z\)
satisfies
\begin{equation}\label{eq:clock}
 z\ge \rho r+O ,
\end{equation}
where \(r\) is the right endpoint of the entropy interval and \(O\)
is the offset in Table~\ref{tab:rates}.
\end{mylemma}

\begin{table}[htbp]
\caption{Certified lower bounds for \(10^6(z-O)/r\), rounded down.
The two tables for each early node use \(o=1,0\), respectively.
The probability is that of the node, before choosing the table.}
\label{tab:rates}
\centering
\begin{tabular}{llrrr}
\toprule
Node & Tables & Probability & \(10^6O\) & Lower bound\\
\midrule
Middle & M & \(1\) on \(M\) & \(0\) & 344.357878\\
Late & R1 & \(16/20\) & \(0\) & 344.895751\\
Early \(0\) & R2, R3 & \(1/20\) & \(15\) & 470.684276\\
Early \(1/2\) & R6, R7 & \(2/20\) & \(0\) & 358.113328\\
Early \(1\) & R4, R5 & \(1/20\) & \(-15\) & 355.283735\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:core}]
By Lemma~\ref{lem:corecert}, for each fixed public choice we have
\[
 \Sc_i+\gamma(ce_i-\K_i)\ge \rho e_i+O.
\]
We apply the offset to the score after mixing the two experiments.
It is essential that both choices of \(o\) at an early node receive
the same offset. The entropy interval and \(o\) can depend on the
order. Nevertheless, for any fixed \(i\in R\) the clock is uniform
because \(R\) was determined before drawing the clocks. Hence
\[
 10^6\E_{\ord}O=\frac{16\cdot0+15+2\cdot0-15}{20}=0 .
\]
On \(M\) the offset is zero. This gives the averaged replacement for
\cite[(3.8)]{SZ}. We may now sum, average and use Lemma~\ref{lem:cost},
obtaining
\[
 \rho(H_0-T)\le S_V+\gamma\E_{\ord}
       \sum_{i\in V}(ce_i-\K_i)\le S_V+\gamma(H_Z-H_0+A).
\]
Here \(\sum_{i\in V}e_i=H_0-T\) holds in every order. The upper
estimate of Lemma~\ref{lem:upper} also holds in every order with the
chosen mark laws.
\end{proof}

\section{The coordinates of low conditional entropy}\label{sec:tail}

The marks on the core help to prove Proposition~\ref{prop:core}.
On the tail we need some unmarked returns in order to compare the
shifted labels with the union before shifting. We explain how much of
the unmarked experiment is used and why the same correction \(A\)
as in \eqref{eq:shift} occurs.

We use the report construction of~\cite[Sections 6--9]{SZ}. The
fraction of the whole experiment reserved for reports is changed from
\(0.09\) to
\begin{equation}\label{eq:reserve}
 \alres=0.084745\le w=1-\frac{0.123628}{0.13507492448}.
\end{equation}
This parameter is denoted by \(\alpha\) in the tail estimates of~\sz.
It is unrelated to the local multiplier in Lemma~\ref{lem:local}.
We retain \(\Lambda=1.075\) and \(K_0=2.14\).

\subsection{Decomposing the cost of the labels}
Fix the public choices. Throughout this section \(i\in I\) and \(x,y\)
denote ordinary absence probabilities in the original pair. Put
\[
 m=\E x\ge s,\qquad b=\E u(x),\qquad e=\E h(x)=e_i\le0.12 .
\]
Here \(b\) is computed without a shifted label. Define a report
\(R_i\) taking values in \(\{0,1,2\}\) as follows.
\begin{itemize}
 \item If \(x,y\le1/2\) and exactly one row misses \(i\), report the
 index of the missing row.
 \item If exactly one of \(x,y\) exceeds \(1/2\) and both rows contain
 \(i\), report the index of the row with the larger predictor.
 \item In all other cases put \(R_i=0\).
\end{itemize}
Choose probabilities \(d_i\) before sampling the rows. Take independent
Bernoulli switches \(O'_i\) with these probabilities, independent of
the rows and signals, and put \(V'_i=O'_i R_i\). The reports are
auxiliary variables used to estimate \(\Delta\). Neither resampling
record is enlarged by them.

Let \(O'\) be the vector of switches and define
\[
 P_i'=(E,E',Z,L_{<i},V'_{<i},U_{>i},W_{>i}),\qquad
 D_i=H(U_i\mid E,U_{>i}),
\]
where the prefixes and suffixes here are taken within \(I\).
For a variation of the current switch probability \(d\), keeping all
other probabilities fixed, write
\begin{align}
 \Delta_i(d)&=H(U_i,W_i\mid P_i',O')-H(L_i,V'_i\mid P_i',O')
                      +dH(R_i\mid C_0),\label{eq:report}\\
 \mathcal A_i(d)&=\gamma\big[\Delta_i(d)-(1-c)D_i\big].\nonumber
\end{align}

\begin{mylemma}\label{lem:telescope}
The quantity \(\mathcal A_i(d)\) is affine in \(d\). To prove
Proposition~\ref{prop:tail} it suffices to choose the switches so that
\begin{equation}\label{eq:localtail}
 \Sc_i+(\gamma c-\rho)e_i\ge\mathcal A_i(d_i)
 \qquad(i\in I).
\end{equation}
\end{mylemma}
\begin{proof}
The conditioning variable \(P_i'\) does not involve the current
switch. Splitting according to this switch proves affinity.
Successively replace the pairs \((U_i,W_i)\) by \((L_i,V'_i)\)
in reading order. By the chain rule, the sum of the first two
terms of \eqref{eq:report} telescopes to
\[
 H(U,W\mid E,E',Z)-H(L,V'_I\mid E,E',Z,O')
       =\Delta-H(V'_I\mid C_0,O').
\]
By subadditivity,
\(H(V'_I\mid C_0,O')\le\sum_{i\in I}d_i H(R_i\mid C_0)\).
Thus \(\sum_{i\in I}\Delta_i(d_i)\ge\Delta\). Summing
\eqref{eq:localtail} and using \(\sum_{i\in I}D_i=D_U\) gives
\[
 \sum_{i\in I}\Sc_i\ge\rho T+
       \gamma\big[\Delta-(1-c)D_U-cT\big].
\]
The right hand side is independent of the public choices. Averaging
proves \eqref{eq:tail}.
\end{proof}

\subsection{The cost with and without a report}
We give the precise substitutions in the estimates of
\cite[Sections 6 and 7]{SZ}. Let
\begin{align*}
 A_N(b)&=\min\{0.305+100b,\,0.4256\},&
 A_S(b)&=\min_{(a,d)\in\mathcal P}\{a+db\},\\
 \Phi_j(b)&=2\gamma bA_j(b)\quad(j=N,S),&
 \Phi_-(b)&=2\gamma b(0.43905-0.5b),
\end{align*}
where \(\mathcal P\) is given in Table~\ref{tab:lines}. The subscripts
\(N,S\) refer to the first and the split estimate of~\sz, respectively.
The function \(\Phi_-\) is an alternative bound when the report is off.

\begin{table}[htbp]
\caption{The eleven pairs defining \(A_S\).}\label{tab:lines}
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(a\)&\(d\)&\(a\)&\(d\)&\(a\)&\(d\)\\
\midrule
0.30672&10&0.32056&3.65&0.34336&1.55\\
0.31094&7&0.32486&3&0.349976&1.38\\
0.31479&5.22&0.33333&2.12&0.4256&0\\
0.31906&4&0.33805&1.8&&\\
\bottomrule
\end{tabular}
\end{table}

Let \(z=(x+y-2xy)/(1-xy)\) when \(xy<1\), and set \(z=1\)
otherwise. On union presence \(z\) is the conditional probability that
exactly one row is missing, given the two prefixes and the signals.
Let \(z'\) be computed from an independent return given \(C_0\).
Using the report of the first return, put
\[
 X_\times=\E[\one_{\{R_i\ne0\}}(2z'-1)_+],\qquad
 b_+=\E[u(y)\one_{\{y>1/2\}}],\qquad
 \loss=\frac{\alres K_0}{6}(b-b_+)^2 .
\]

\begin{mylemma}[Report bounds]\label{lem:reports}
For every choice of the preceding switch probabilities,
\begin{equation}\label{eq:off}
 \mathcal A_i(0)\le\min\{\Phi_N(b),\Phi_-(b)\}.
\end{equation}
For \(0.0000075\le b\le0.0548\) there are \(0\le\tau\le0.24\)
and \(k\ge0\), determined by the law of the rows, such that
\begin{equation}\label{eq:on}
 \mathcal A_i(\tau)+\loss\le\Phi_S(b)+\gamma\tau k X_\times,
 \qquad \gamma\tau k\le\alres\Lambda/2 .
\end{equation}
Outside this range we can use \(\tau=0\) and
\(\mathcal A_i(0)\le\Phi_S(b)\) without a loss term.
\end{mylemma}
\begin{proof}
Put \(q=\PP(X_i=0\mid E,U_{>i})\),
\(t_i=\PP(U_i=1\mid E,U_{>i})\) and \(\mu=\E t_i\).
The pairing used in Lemma~\ref{lem:pair}, first for fixed future
labels and then for a fixed prefix, gives \(t_i\le u(q)\) and
\(\mu\le b\), respectively. Thus \(D_i=\E h(t_i)\ge2(\ln2)\mu\).

For the first comparison of~\cite[(6.5)]{SZ} use
\[
 (s_0,\ell_0,A_0,D_0)=(0.5958,0.4785,0.305,100).
\]
Here the coefficient \(0.315\) has been decreased to \(0.305\).
This stronger conditional inequality requires a new check, which
succeeds on \(2\,255\) boxes. After averaging, the three comparisons
of~\cite[Section 6.1]{SZ} give
\begin{equation}\label{eq:joint}
 \mathcal A_i(0)/\gamma\le
  2(\widetilde A\mu+D_0\mu^2)-2(m-s)(D_i-\ell_0\mu)
\end{equation}
for the triples
\[
 (\ell_0,\widetilde A,D_0)\in
 \{(0.4785,0.305,100),\ (0.4669,0.4256,0),\
   (0.4589,0.43905,-0.5)\}.
\]
In the last comparison one uses
\(0.439+0.4589(s-0.5957)\le0.43905\).
The last term in \eqref{eq:joint} is nonpositive. Each quadratic is
increasing up to \(b\le e/(2\ln2)\le0.12/(2\ln2)\), so replacing
\(\mu\) by \(b\) proves \eqref{eq:off}.

For the report on, we apply the reduction to scalar inequalities in
\cite[Section 7]{SZ}. We specify how the changed constants enter.
For \(b>0\) the second parameter used to select a box is
\[
 \beta=\E\sqrt{\frac{t_i}{b}\frac{q-t_i}{m}}\in[0,1].
\]
The bound follows by Cauchy--Schwarz and \(\mu\le b\).
The box containing \((b,\beta)\) specifies \(\tau\) and a number
\(R_*\ge1\), with \(k=\ln R_*\). The tests for this box must bound
\((\mathcal A_i(\tau)+\loss-\gamma\tau kX_\times)/(2\gamma b)\)
by \(A_S(b)\). In particular the term involving the reserve in
\cite[(7.4)]{SZ} is now bounded using
\[
 \tau(c_b-\ell_b)b_+ +
       \frac{\alres K_0}{12\gamma}\frac{(b-b_+)^2}{b}
 \le b\max\left\{\tau(c_b-\ell_b),\frac{\alres K_0}{12\gamma}\right\},
\]
where \(c_b=\ln((1+s)/b)+1.65\) and
\(\ell_b=\ln((p+2s/R_*+2b(1-1/R_*))/b)\).
This follows by convexity in \(b_+\in[0,b]\).

The certificate checks \cite[(7.5)]{SZ} and the scalar inequality
following it with this reserve. On a band \([l,h_*]\) the resulting
uniform upper bound is compared with each of the eleven lines at
\(l\), which suffices since their slopes are nonnegative. It also
checks \(\gamma\tau\ln R_*\le\alres\Lambda/2\) in each box.
These tests prove \eqref{eq:on} by the cited reduction. Their coverage
is recorded in Section~\ref{sec:checks}.

For \(b\le0.0000075\), \(A_N(b)\le0.30575\le A_S(b)\).
For \(b\ge0.0548\) both functions are \(0.4256\), as is seen by
evaluating the lines in Table~\ref{tab:lines} at the left endpoint.
The last assertion follows from \eqref{eq:off}.
\end{proof}

\subsection{Paying for the report}
It remains to compare the cost in Lemma~\ref{lem:reports} with the
score. We make explicit the two analytic bounds used for this purpose.
Write \(N_0=B+3/4\), \(u_0=\E h(xy)\), and let \(D_2\) be the relative
entropy of two Bernoulli laws. For \(a>0\) put
\[
 f(r)=r\sqrt{(1-r^2)[2.7+50(r^2-0.94)_+^2]},\qquad
 L_a(z)=\sup_{0\le r\le1}\{af(r)-1.5D_2(z\|r)\}.
\]
For \(0<a\le0.23\), take \(k_a=0.63\) if \(a\le0.21\), and
\(k_a=0.62\) otherwise. Write
\[
 J_{k_a}(x,y)=
 \frac{4k_a xy\one_{\{x,y\ge1/4\}}}
 {10+x/(1-x)+y/(1-y)}
\]
with value zero at a unit argument. From \cite[(8.5)--(8.8)]{SZ}
the first lower bound for \(\Sc_i\) is
\begin{equation}\label{eq:gainN}
 N_0u_0-(B+1)e+\E[(1-xy)L_a(z)]-(1-m^2)a^2+
       a\E J_{k_a}(x,y).
\end{equation}
This holds separately for both experiments.

For the split estimate let \(\alpha_0=\alres\) and let \(w_T\) be
the parameter supplied for the chosen moment band in Section~\ref{sec:moments}.
Put
\[
 w_u=\min\{w_T,0.06799\},\qquad
 w_m=\frac{w_T-\alpha_0w_u}{1-\alpha_0},\qquad
 g_{\rm split}=-\frac{\alpha_0 w_u^2+(1-\alpha_0)w_m^2}{2.23}.
\]
We can take a fraction \(\alpha_0\) of the whole experiment from
the unmarked returns by \eqref{eq:reserve}. The remainder consists of
unmarked weight \(w-\alpha_0\) and marked weight \(1-w\). We use
\(w_u\) on the reserved part and \(w_m\) on the remainder.
This gives the average coefficient \(w_T\), and \(g_{\rm split}\) accounts for
the two squares separately. The required inequalities are
\[
 0\le w_u\le w_m\le0.44,\qquad
 2(0.06799)\le2.23(0.061),\qquad 2(0.44)\le2.23(0.4).
\]
Define
\[
 L_S(z)=
 \begin{cases}
  g_{\rm split}+w_Tu(z)&z\le7/8,\\
  (1-\alpha_0)\displaystyle\sup_{0.8\le r\le1}
      \{af(r)-1.5D_2(z\|r)\}&z>7/8 .
 \end{cases}
\]
By \cite[Section 8.2, in particular (8.9)--(8.11)]{SZ}, the second
lower bound for \(\Sc_i\) is
\begin{equation}\label{eq:gainS}
 \begin{split}
 N_0u_0-(B+1)e+\E[(1-xy)L_S(z)]-(1-\alpha_0)(1-m^2)a^2\\
 {}+\alpha_0\Lambda X_\times/2-\loss .
 \end{split}
\end{equation}
Here the last two terms may both be omitted when no report is needed.
In the proof of this estimate the unmarked returns give the positive
term by conditioning on \(C_0\). The negative term is bounded using
\(2(1-xy)(z-1/2)_+\le xy\) for \(x,y\le1/2\). Both terms therefore
scale with the same reserved fraction. The comparisons for a fixed
pair of histories in~\cite[(8.10)]{SZ} are independent of this
fraction.

On subtracting \(\mathcal A_i(\tau)\) from \eqref{eq:gainS} and
using \eqref{eq:on}, the two occurrences of \(\loss\) cancel.
The remaining term involving the two returns is
\[
 (\alres\Lambda/2-\gamma\tau k)X_\times\ge0 .
\]
This explains the second requirement in \eqref{eq:on}.

We may now take a convex combination of the bounds for
\eqref{eq:localtail}, with weights \(\xi,1-\xi\) for
\eqref{eq:gainN} and \eqref{eq:gainS}, respectively. Here \(\xi\)
is local to the tail. By Lemma~\ref{lem:telescope} the corresponding
choice is \(d_i=(1-\xi)\tau\). The costs are \(\Phi_N,\Phi_S\),
respectively. Some rows of the moment table use \(\Phi_-\) for both
costs. In these rows use \eqref{eq:off} with \(d_i=\alpha_0=0\).
This only changes the local use of the reserve. The actual mixture
in \eqref{eq:score} is unchanged.

\subsection{The comparison of moments}\label{sec:moments}
We give the reduction of the last comparison to scalar inequalities.
This also specifies which parts of~\cite[Section 9]{SZ} must be
checked again when \(\gamma,\rho,\alres\) and the costs change.

Let \(Q\) have the common law of \(x,y\). For \(j\ge2\) put
\[
 \phi_j(q)=\frac{q-q^j}{\sqrt{j(j-1)}},\qquad
 \phi(q)=(\phi_j(q))_{j\ge2}.
\]
Expanding binary entropy in a series gives
\[
 xh(y)+yh(x)-h(xy)=\langle\phi(x),\phi(y)\rangle .
\]
Thus \(2me-u_0=\|\E\phi(Q)\|^2\). Write \(g(q)\) for the scalar
projection of \(\phi(q)\) onto the unit vector in the direction
of \(\phi(1/2)\), and let \(w_\perp(q)\) be the length of the
orthogonal component. Both quantities are nonnegative.
We partition the possible directions of \((\E g(Q),\E w_\perp(Q))\)
as in~\cite[(9.1)]{SZ}. Parametrize a unit direction by
\((2t/(1+t^2),(1-t^2)/(1+t^2))\). Choose the interval
\([a_0,b']\) containing \(t\) from the consecutive endpoints
\[
 0,\ 0.2,\ 0.35,\ 0.5,\ 0.6,\ 0.68,\ 0.76,\ 0.84,\ 0.92,\ 1 .
\]
At the zero vector any interval will do. In this subsection write
\[
 U_*=\frac{a_0+b'}{1+a_0b'},\qquad
 V_*=\frac{1-a_0b'}{1+a_0b'},\qquad
 G(q)=U_*g(q)+V_*w_\perp(q),\qquad Z_*=\E G(Q).
\]
The scalar product of \((U_*,V_*)\) with any unit direction in this
sector is at least one. The bounds of~\cite[(9.1)]{SZ} give
\begin{equation}\label{eq:sector}
 2me-u_0\le Z_*^2\le (U_*^2+V_*^2)me/2,\qquad
 0.723b\le\E g(Q)\le\frac{2b'}{1+b'^2}Z_* .
\end{equation}

We use a piecewise affine lower bound for \(L_a\) in
\eqref{eq:gainN} or \(L_S\) in \eqref{eq:gainS}. Its endpoint
values are \(g_0\le0\), \(g_1\ge0\), and its slope drops at the
internal knots \(q_j\) are denoted by \(\beta_j\), of either sign.
For the split estimate we include \(1/2,7/8\) and use the lesser
of the two values at the cut \(7/8\). The interpolant has the form
\[
 (1-q)g_0+qg_1+\sum_j\beta_j K_{q_j}(q),
 \qquad K_r(q)=\min\{r,q\}-rq .
\]
The identity \(z/(1-z)=x/(1-x)+y/(1-y)\) implies
\begin{equation}\label{eq:odds}
 0\le (1-y)K_r(x)+(1-x)K_r(y)-(1-xy)K_r(z)
 \le K_r(x)K_r(y)/r .
\end{equation}
Indeed, after dividing by \((1-x)(1-y)(1-r)\) this says that
\(\min\{u,R\}+\min\{v,R\}-\min\{u+v,R\}\) lies between zero and
\(\min\{u,R\}\min\{v,R\}/R\), where \(u,v,R\) are the odds for
\(x,y,r\). If both \(u,v\le R\) the upper bound follows from
\((R-u)(R-v)\ge0\). Otherwise it is immediate. The cases at the
boundary follow by continuity.

Set
\[
 X_0=\sum_j\beta_j\E K_{q_j}(Q),\qquad
 Y_0=\sum_j(\beta_j)_+\frac{(\E K_{q_j}(Q))^2}{q_j},
 \qquad C(m)=2N_0m-B-1+\gamma c-\rho .
\]
In the first estimate put \(h_a=1\), \(J_*=\E J_{k_a}(x,y)\), and
in the second put \(h_a=1-\alpha_0\), \(J_*=0\). Using
\eqref{eq:sector} and \eqref{eq:odds} in the two estimates shows that
the corresponding differences in \eqref{eq:localtail} are bounded
below by
\begin{equation}\label{eq:Pm}
 \begin{split}
 P_m={}&C(m)e-\Phi(b)-N_0Z_*^2-(1-m^2)h_a a^2\\
       &+(1-m)^2g_0+2m(1-m)g_1+2(1-m)X_0-Y_0+aJ_* .
 \end{split}
\end{equation}
Here \(\Phi\) is the cost for the estimate under consideration.
In deriving this expression one uses the upper bound in
\eqref{eq:odds} only for positive slope drops. This is the reason
for the positive part in \(Y_0\).

\begin{mylemma}\label{lem:mean}
Retain \(Q\) with probability \(t_0=s/m\), independently, and set it
to zero otherwise. Call the resulting variable \(Q_s\). In each of the
two estimates, with the parameters selected for \(Q_s\) in the moment
table, we have
\[
 P_m\ge\frac{m(1-m)}{s(1-s)}P_s .
\]
\end{mylemma}
\begin{proof}
The operation on the predictor law preserves the sector and
multiplies \(b,e,Z_*,X_0\) by \(t_0\). Both \(Y_0\) and \(J_*\)
are multiplied by \(t_0^2\). For every cost used above,
\begin{equation}\label{eq:scaling}
 \Phi(t_0 b)\ge t_0^2\Phi(b),\qquad
 \Phi(b)\le 2\gamma(0.43905)b\le M_*e,\quad
 M_*=\frac{2\gamma(0.43905)}{2L},
\end{equation}
where \(L\) is the certified lower bound for \(\ln2\). For the
first inequality, each line \(a+db\) contributes the nonnegative
difference \(2\gamma a t_0(1-t_0)b\) before taking minima.
The same reasoning applies to \(\Phi_-\). The second inequality
uses \(h(q)\ge2(\ln2)u(q)\).

We recall how \(Y_0\) is bounded. In a band \([l,h_*]\) for
\(z_s=\E G(Q_s)\), \eqref{eq:sector} gives the cap
\[
 b_s:=\E u(Q_s)\le b_*=
 \min\left\{\frac{0.12}{2L},\frac{2b'h_*}{(1+b'^2)\,0.723}\right\}.
\]
For an internal knot \(q_j\) we have
\[
 \frac{\E K_{q_j}(Q_s)}{q_j}\le c_j:=
 \min\left\{\frac{0.12(1-q_j)}{h(q_j)},\
            \frac{s(1-q_j)}{q_j},\
            b_*\max\left(1,\frac{1-q_j}{q_j}\right)\right\}.
\]
The three estimates follow respectively from the chords of \(h\)
through \(q_j\), the bound \(K_{q_j}(x)\le(1-q_j)x\), and the bound
\(K_{q_j}(x)\le\max(q_j,1-q_j)u(x)\). A lower bound on \(h(q_j)\)
in the denominator suffices.

As in~\cite[Section 9]{SZ}, the finite test chooses
\(d_j\le2(1-s)\beta_j-c_j(\beta_j)_+\) and checks
\[
 2(1-s)\sum_j\beta_jK_{q_j}(x)-V_0(x)\le0.2h(x),
 \qquad V_0(x)=\sum_jd_jK_{q_j}(x).
\]
Testing at the knots suffices by concavity of \(h\).
It follows that \(Y_0\le0.2(m/s)e\) and that
\(2(1-s)X_{0,s}-Y_{0,s}\ge\E V_0(Q_s)\).

Subtracting the scaled expression \eqref{eq:Pm} at mean \(s\)
from the one at mean \(m\), and using \eqref{eq:scaling}, yields
\begin{align*}
 P_m-\frac{m(1-m)}{s(1-s)}P_s
 \ge (m-s)\bigg[&
 2N_0e+\frac{C(s)e}{1-s}
 -\frac{N_0Z_*^2+Y_0+\Phi(b)}{m(1-s)}\\
 &+\frac{1-m}{s}h_a a^2+\frac{aJ_*}{m(1-s)}
                       -\frac{1-m}{s}g_0\bigg].
\end{align*}
The last three terms are nonnegative. By \eqref{eq:sector} and the
bounds just proved, the following scalar test suffices in each sector,
\begin{equation}\label{eq:meantest}
 \frac{N_0(U_*^2+V_*^2)}2+\frac{0.2}s+\frac{M_*}s
 <2N_0(1-s)+C(s).
\end{equation}
The verifier checks this inequality with
\(C(s)=2N_0s-B-1+\gamma c-\rho\).
\end{proof}

\subsection{Finishing the tail estimate}
For clarity, we describe the last finite test. Square brackets
denote a weighted mean of the two bounds with weights \(\xi,1-\xi\).
The parameters \(a\) and the interpolants may differ between the
bounds. On an ordinary band put
\(\omega=[2\gamma A_j(b_*)]\) for \(j=N,S\), and \(o=0\).
For a band using \(\Phi_-\) in both bounds take a tangent at the
supplied value \(b_0\), so that
\[
 -\Phi_-(b_s)\ge-\omega b_s+o,\qquad
 \omega=2\gamma(0.43905-b_0),\qquad o=-\gamma b_0^2.
\]
In either case \(-[\Phi(b_s)]\ge-\omega b_s+o\).

For the first bound the kernel \(J_{k_a}\) is positive semidefinite,
as one sees by expressing its reciprocal denominator as an integral
of exponentials. Hence for any anchor \(r\) and weight \(d\),
\[
 \E J_{k_a}(x,y)\ge
       2d\E J_{k_a}(x,r)-d^2J_{k_a}(r,r).
\]
Use \(d=0.61\), \(r=1-2.2((l+h_*)/2)^2\) in the first estimate and
\(d=0\) in the second. For each of the two estimates form
\begin{align*}
 F_j(x)&=V_0(x)+2adJ_{k_a}(x,r),\\
 I_j&=(1-s)^2g_0+2s(1-s)g_1-(1-s^2)h_a a^2-ad^2J_{k_a}(r,r).
\end{align*}

\begin{mylemma}[Moment certificate]\label{lem:moments}
For the bands in the accompanying certificate there exist
\(A_1,B_1,C_1\), with \(B_1\le0\), for which
\begin{align}
 (C(s)-B_1)h(x)-\omega u(x)-A_1x+[F_j(x)]
 &\ge C_1G(x) &&(0\le x\le1),\label{eq:moment1}\\
 A_1s+0.12B_1+C_1z-N_0z^2+[I_j]+o
 &>0 &&(z=l,h_*).\label{eq:moment2}
\end{align}
Within each sector consecutive bands meet, and the final right
endpoint covers the upper bound for \(z_s\) in \eqref{eq:sector}.
\end{mylemma}

\begin{proof}[Proof of Proposition~\ref{prop:tail}]
In a covered band, average \eqref{eq:moment1} at \(Q_s\). Using
\(\E Q_s=s\), \(B_1\E h(Q_s)\ge0.12B_1\) and the preceding estimates
in \eqref{eq:Pm} yields
\[
 [P_s]\ge A_1s+0.12B_1+C_1z_s-N_0z_s^2+[I_j]+o .
\]
The right hand side is concave in \(z_s\) and positive at both ends
by \eqref{eq:moment2}. The common factor of Lemma~\ref{lem:mean}
now gives \([P_m]\ge0\). This proves \eqref{eq:localtail} for the
specified switch probability.

For completeness we specify how the ranges outside these bands
are handled. We use~\cite[Section 9.2]{SZ} with the report off.
If \(e=0\), then \(b=\mu=D_i=0\) and the assertion follows from
\eqref{eq:off} and~\cite[(8.2)]{SZ}. This includes \(m=1\).
If \(m\ge0.81\), then \(u_0\ge1.5me\) by the bound
\((\E\|\phi(Q)\|)^2\le me/2\) of~\sz. The scalar test is
\[
 1.5(0.81)N_0-B-1+\gamma c-\rho>M_* .
\]
Finally suppose \(m<0.81\) and \(z_s\) is below the first lower
endpoint \(z_0\). Put
\[
 R_0=1.415(0.81)z_0/s,\qquad
 C_*=C(s)-\frac{2\gamma A_N(R_0/0.723)}{2L}.
\]
The argument of~\cite[Section 9.2]{SZ} gives
\(\E\|\phi(Q)\|\le R_0\) and \(b\le R_0/0.723\).
For \(e\ge10^{-6}\) the verifier checks \(C_*10^{-6}>N_0R_0^2\).
For \(0<e<10^{-6}\) we use the small-entropy estimate there, with
the same cut at \(0.9999\). Its scalar conditions, including
\(C_*>24N_0(1.415z_0)\), are checked with the new constants.

All switch probabilities depend only on laws for the fixed order
and may be chosen simultaneously. Lemma~\ref{lem:telescope}
completes the proof.
\end{proof}

\section{Computer verification}\label{sec:checks}

We describe the finite calculations used in Lemmas~\ref{lem:corecert},
\ref{lem:reports}, \ref{lem:mean} and~\ref{lem:moments}. An important
distinction is that the ten-atom comparison \eqref{eq:ten} does not
involve \(e_i\), the price or the moment band. In particular we may
use a previously verified collection of templates on a new interval
provided we check \eqref{eq:corner} with the new interval and
the actual price on every band. We use the verification files
of~\sz\ at commit \texttt{89ce975} as the starting point.

\subsection{The ten-atom comparison}
We recall why the test over all probability measures in
\eqref{eq:ten} reduces to one-dimensional subdivision. For fixed
templates write
\[
 c_{uv}=B\ln\kappa_{uv}+\tfrac12(L_j(u)+L_k(v))+f_j(u)f_k(v).
\]
Distinguish the atom \((0,0)\), denoted by \(0\) in this paragraph,
and use \(u\) for a whole atom. Write \(D=(q,(1-q)\pi)\) and fix a
positive reference distribution \(r'=(a',(1-a')\sigma)\). Let
\(\ell_u\) be the mean negative log probability under \(r'\) of
the four binary outcomes defining \(F\), when the observed atom is
\(u\). Put
\[
 g_0=\ell_0+\ln a'-c_0,\qquad
 g_u=\ell_u+B\ln r'_u+(1-B)\ln(1-a')-c_u\quad(u\ne0).
\]
The lower bound of~\cite[Section 5]{SZ} for the difference between
the two sides of \eqref{eq:ten} is
\begin{equation}\label{eq:interval}
 qg_0+(1-q)\min_{u\ne0}g_u+(1-B)h(q).
\end{equation}
Indeed, by first revealing whether the distinguished atom occurs,
the average divergence of the four binary events is bounded above
by \(D_2(q\|a')+(1-q)\KL(\pi\|\sigma)/2\). Here one uses the bound
of~\sz\ on the sum of singleton divergences, namely
\(\sum_u D_2(\pi_u\|\sigma_u)\le2\KL(\pi\|\sigma)\).
Writing entropy as cross-entropy minus divergence now leaves a
nonnegative term \((B-1/2)(1-q)\KL(\pi\|\sigma)\). Dropping this
term and minimizing the linear part in \(\pi\) gives \eqref{eq:interval}.

For a fixed reference the expression in \eqref{eq:interval} is
concave in \(q\). If its lower bounds at the two ends of a closed
interval are nonnegative for the same reference, the whole interval
passes. Otherwise the checker subdivides. The alternative C
implementation may also retain a lower bound for the discarded
divergence. Permuting the two rows in either return permutes the
four events, and exchanging the two returns transposes the law.
Thus it is enough to check unordered template pairs, including the
diagonal.

The inherited comparisons cover 303 intervals. Combining identical
grids and template matrices while retaining their additive shifts gives
50 groups and \(143\,163\,573\) pair tests in the C++ implementation.
An independent C implementation using MPFR has also been run on the
same templates and shifts, separately for all 303 intervals. The
additional 32 collections used on \(M\) are checked by both
implementations in the present certificate.

\subsection{The core estimates}
For each entropy interval the verifier checks that the bands cover
\([0,p]\), verifies the price by Proposition~\ref{prop:price} and
Lemma~\ref{lem:triangle}, and checks \eqref{eq:corner} at the actual
endpoints of the entropy interval. It uses the interval's upper
endpoint in \eqref{eq:clock}. For \(R2\) through \(R7\) the last
interval is truncated at \(0.675\), which is permitted by
\eqref{eq:regions}. On \(M\) two of the original 77 intervals are
split, at \(0.4925\) and \(0.57375\). Table~\ref{tab:counts} gives
the counts, excluding the 15 auxiliary unmarked intervals for which
there are a further \(106\,704\) corner tests.

\begin{table}[htbp]
\caption{Coverage of the price and rectangle comparisons.}
\label{tab:counts}
\centering
\begin{tabular}{lrrr}
\toprule
Tables & Entropy intervals & Moment bands & Rectangle corners\\
\midrule
M & 79 & 950 & \(5\,234\,016\)\\
R1 & 31 & 599 & \(4\,468\,116\)\\
R2--R7 & 180 & \(1\,800\) & \(11\,234\,880\)\\
\bottomrule
\end{tabular}
\end{table}

The least value of \(10^6(z-O)/r\), rounded down to six decimal
places, is \(344.357878\) on \([0.47,0.47666667]\) in \(M\).
On \(R\) it is \(344.895751\) on \([0.64,0.6425]\) in R1.
The comparison with \(344\) is performed before any such rounding.
This proves Lemma~\ref{lem:corecert}.

\subsection{The tail estimates}
The three comparisons used in \eqref{eq:joint}, in the order displayed
there, use \(2\,255\), \(3\,743\) and \(3\,419\) boxes. The report
test in Lemma~\ref{lem:reports} uses 476 bands, \(2\,484\) boxes
and \(62\,123\) one-dimensional intervals. For the Gibbs inequality
of~\cite[(8.10)]{SZ}, the four-corner test is applied after recursive
subdivision. The bounds on the charges are recomputed on each
subrectangle. The calculation ends with 444 accepted cells.

For Lemma~\ref{lem:moments}, the verifier checks the bounds on the
interpolants, \eqref{eq:meantest}, the scalar tests at the uncovered
ends and the two comparisons \eqref{eq:moment1}--\eqref{eq:moment2}.
For \eqref{eq:moment1} it splits at the interpolation knots and at
\(1/4,1/2\), retaining both one-sided values at the cut \(1/4\)
of the kernel \(J_{k_a}\). On each piece the left hand side is
concave, since \(C(s)-B_1\ge0\) and the nonzero part of the kernel
with fixed anchor is a positive multiple of
\(x(1-x)/(a'(1-x)+x)\) for some \(a'>0\).
The right hand side is bounded above on each subinterval by a
linear function using the enclosure of \(G(x)/x\) in
\cite[Section 9.1]{SZ}. The endpoint tests, with further
subdivision as required, use \(153\,019\) intervals in 985 moment
bands over the nine sectors. These checks finish the numerical
part of the proof of Theorem~\ref{th:main}.

\subsection{Reproducibility}
The programs and data are available at
\url{https://github.com/bogdan27182/ucs-1}, with instructions for
running them. The programs also use the verification files of Shao and Zhou~\sz.
The verification begins with the tail, the unmarked intervals and the inherited
template pairs. It then checks the estimates on \(R\) and \(M\),
including the additional template pairs on \(M\). Finally it compares
\(pK/(K-\rho)\) with the fraction in Theorem~\ref{th:main} by rational
arithmetic.

The verification uses integer and rational arithmetic and outward
interval bounds. For instance, after reduction to \(1\le x\le2\),
one may enclose \(\ln x\) using
\[
 \ln x=2\sum_{j\ge0}\frac{z^{2j+1}}{2j+1},\qquad z=\frac{x-1}{x+1}.
\]
The ratio of successive terms is at most \(1/9\), so the first
omitted term times \(9/8\) bounds the remainder. The linear programs
used to find the data need not be solved again.

The repository also contains a Lean formalization of the deduction of
Theorem~\ref{th:main} from the entropy estimates, which are taken as
hypotheses.

\paragraph{Acknowledgements.}
We thank Mark Watson for pointing out a missing term in the proof of
Lemma~\ref{lem:corner} in the first version of this paper.

\paragraph{Use of generative AI.}
We used generative AI systems to develop and review the proof, to write
the verification programs and the Lean formalization, and to prepare the
manuscript. We directed the search, checked the proof and take full
responsibility for the manuscript.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{\refname}
\bibliographystyle{amsplain}
\bibliography{biblio}

@misc{AHS,
  author={Alweiss, Ryan and Huang, Brice and Sellke, Mark},
  title={Improved lower bound for {Frankl}'s union-closed sets conjecture},
  year={2022},
  note={\href{https://arxiv.org/abs/2211.11731}{arXiv:2211.11731}}
}

@misc{BS,
  author={Bruhn, Henning and Schaudt, Oliver},
  title={The journey of the union-closed sets conjecture},
  year={2013},
  note={\href{https://arxiv.org/abs/1309.3297}{arXiv:1309.3297}}
}

@misc{CL,
  author={Chase, Zachary and Lovett, Shachar},
  title={Approximate union closed conjecture},
  year={2022},
  note={\href{https://arxiv.org/abs/2211.11689}{arXiv:2211.11689}}
}

@misc{Correia,
  author={Correia, Tom{\'a}s},
  title={Breaking the two-fifths barrier for {Frankl}'s union-closed sets conjecture via resampled labelled unions and four-indicator divergence certificates},
  year={2026},
  note={\href{https://aixiv.online/abs/2612.03902}{aiXiv:2612.03902}}
}

@misc{Gilmer,
  author={Gilmer, Justin},
  title={A constant lower bound for the union-closed sets conjecture},
  year={2022},
  note={\href{https://arxiv.org/abs/2211.09055}{arXiv:2211.09055}}
}

@misc{Long,
  author={Long, Christopher D.},
  title={Beyond two fifths in {Frankl}'s union-closed sets conjecture via coupled resampling and ordered entropy projections},
  year={2026},
  note={\href{https://hexagonmath.org/abs/2612.01607}{Hexagon:2612.01607v1}}
}

@misc{Pebody,
  author={Pebody, Luke},
  title={Extension of a method of {Gilmer}},
  year={2022},
  note={\href{https://arxiv.org/abs/2211.13139}{arXiv:2211.13139}}
}

@article{Reimer,
  author={Reimer, David},
  title={An average set size theorem},
  journal={Combinatorics, Probability and Computing},
  volume={12},
  number={1},
  year={2003},
  pages={89--93},
  note={\href{https://doi.org/10.1017/S0963548302005230}{doi:10.1017/S0963548302005230}}
}

@misc{Sawin,
  author={Sawin, Will},
  title={An improved lower bound for the union-closed set conjecture},
  year={2022},
  note={\href{https://arxiv.org/abs/2211.11504}{arXiv:2211.11504}}
}

@misc{SZ,
  author={Shao, Weizhi and Zhou, Yuxuan},
  title={A frequency bound above 0.4042 for union-closed families},
  year={2026},
  note={Preprint \href{https://aixiv.online/html/2612.04396v1}{aiXiv:2612.04396v1}.
  \href{https://github.com/Puniru01/frankl-4042/tree/89ce975f63f5c2d6680535bca9ca1281b4c7088a}{Verification files at commit \texttt{89ce975}}}
}

@misc{YZ,
  author={Yang, Yaoran and Zhang, Yutong},
  title={A two-fifths bound for union-closed families},
  year={2026},
  note={\href{https://aixiv.online/abs/2612.04137}{aiXiv:2612.04137}}
}
\authoraddresses
\end{document}